\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[total={151mm,233mm},top=30mm,headheight=15pt,headsep=11pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{RGB}{19,70,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Mingon Kim},pdftitle={A finite-difference test for real-rooted Jensen polynomials}}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\J}{J_{d,m}}
\newcommand{\authorinfo}{\par\bigskip\noindent\rule{\linewidth}{0.35pt}\par
\noindent\small\textsc{Mingon Kim}\quad Independent researcher, Busan, Republic of Korea\\
\href{mailto:nut40000000@gmail.com}{\texttt{nut40000000@gmail.com}}\qquad
\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\begin{minipage}{\linewidth}\centering A finite-difference test for~real-rooted~Jensen~polynomials\end{minipage}\par}
\vspace{9pt}
{\large Mingon Kim}\par
\vspace{4pt}
{\small 13 December 2026}
\end{center}
\begin{abstract}
We give a necessary condition for a Jensen polynomial to have only real
zeros. It bounds an alternating binomial sum over the whole row in
terms of its last three entries. For positive sequences, a bound on
adjacent Tur\'an ratios and a limiting ratio of one give an explicit
estimate valid simultaneously for all eligible degrees and shifts.
A one-parameter family of cubics violates the test even though both
adjacent triples of the underlying sequence are strictly log-concave.
The proofs are formalized in Lean 4.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} 26C10, 39A70, 68V20.\\
\textit{Keywords.} Jensen polynomials, finite differences, real zeros, log-concavity.}

\section{A test on one row}
Let $b=(b_k)_{k\ge0}$ be a real sequence. For integers $d\ge2$ and
$m\ge0$, put
\[
 \J(X)=\sum_{k=0}^d\binom{d}{k}b_{m+k}X^k,\qquad
 S_{d,m}=\sum_{k=0}^d(-1)^k\binom{d}{k}b_{m+k}.
\]
Thus $S_{d,m}=\J(-1)$ is the signed finite difference of order $d$.
We call a polynomial hyperbolic if it splits into linear factors over
$\R$, allowing multiple zeros.

For the partition function, Griffin, Ono, Rolen and Zagier
\cite{gorz} proved eventual hyperbolicity for each fixed degree.
Larson and Wagner \cite{lw} studied the first shift beyond which
hyperbolicity persists. Banerjee, Bringmann and Rolen \cite{bbr}
developed criteria for arithmetic sequences under asymptotic
hypotheses. A complementary question concerns a single row.
Can its hyperbolicity be ruled out using one alternating sum and a
few coefficients, without estimating individual zeros?

\begin{theorem}\label{finite}
Suppose $b_{m+d}\ne0$ and write
\[
 a=\frac{b_{m+d-1}}{b_{m+d}},\qquad
 v=\frac{b_{m+d-2}}{b_{m+d}}.
\]
If $\J$ is hyperbolic, then
\begin{equation}\label{test}
 \left(\frac{S_{d,m}}{b_{m+d}}\right)^2
 \le \left((1-a)^2+(d-1)(a^2-v)\right)^d .
\end{equation}
\end{theorem}
The right side uses the last three entries before binomial weighting.
The sum on the left retains all the entries. This distinction matters
even for cubics, as Example~\ref{cubic} shows.

\newpage
\begin{proof}[Proof of Theorem~\ref{finite}]
Write $\J(X)/b_{m+d}=\prod_{i=1}^d(X+r_i)$ with $r_i\in\R$.
The coefficients of $X^{d-1}$ and $X^{d-2}$ give
\[
 \sum_i r_i=da,\qquad
 \sum_i r_i^2=d^2a^2-d(d-1)v.
\]
Consequently
\[
 \frac1d\sum_i(r_i-1)^2=(1-a)^2+(d-1)(a^2-v).
\]
Apply the arithmetic--geometric mean inequality to $(r_i-1)^2$.
Their product is the left side of \eqref{test}.
\end{proof}

\begin{example}\label{cubic}
For $u\ge3$ take $b_m,b_{m+1},b_{m+2},b_{m+3}$ equal to
$1,u,u+1,u+2$, respectively. Both adjacent triples satisfy strict
log-concavity, since $u^2>u+1$ and $(u+1)^2>u(u+2)$. Yet $J_{3,m}$
has a nonreal zero. Indeed, $S_{3,m}=2-u$, and the base on the right
of \eqref{test} is $3/(u+2)^2$. Hyperbolicity would imply
\[
 (u-2)^2(u+2)^4\le27,
\]
whereas the left side is at least $5^4$.
\end{example}

\section{An estimate from adjacent ratios}
Suppose now that $b_k>0$ for all $k$. Define
\[
 q_k=\frac{b_k}{b_{k+1}},\qquad
 Q_k=\frac{b_k b_{k+2}}{b_{k+1}^2}.
\]
The exponent $3/2$ below is motivated by the second log-differences
studied for partitions by Chen, Wang and Xie \cite{cwx}. Odlyzko
\cite{od} studied high-order differences of the partition function
itself. We separate a bound on the ratios from the problem of
estimating the alternating sum.

\begin{theorem}\label{tail}
Let $q_k\to1$ and let $C\ge0$. For a row of degree $d\ge2$ and
shift $m\ge0$ set $j=m+d-2$ and $s=\sqrt{j+1}$. Assume
\begin{equation}\label{hyp}
 q_k\le1,\qquad |1-Q_k|(k+1)^{3/2}\le C\qquad(k\ge j).
\end{equation}
If $\J$ is hyperbolic, then
\begin{equation}\label{final}
 \left(\frac{S_{d,m}}{b_{m+d}}\right)^2
 \le \left(\frac{4C^2}{s^2}+\frac{(d-1)C}{s^3}\right)^d.
\end{equation}
\end{theorem}

\newpage
\begin{proof}
The two identities
\begin{align*}
 q_{k+1}-q_k&=q_{k+1}(1-Q_k),\\
 q_{k+1}^2-\frac{b_k}{b_{k+2}}&=q_{k+1}^2(1-Q_k)
\end{align*}
control different terms of \eqref{test}. At $k=j$ the second gives
$|a^2-v|\le C/s^3$. For the first, use $0<q_{k+1}\le1$ in
\eqref{hyp} to get $|q_{k+1}-q_k|\le C/(k+1)^{3/2}$.
For $k\ge1$,
\[
 \frac{1}{(k+1)^{3/2}}\le
 \frac{2}{\sqrt{k}}-\frac{2}{\sqrt{k+1}}.
\]
Indeed, rationalizing the difference reduces the inequality to
$\sqrt{k}(\sqrt{k}+\sqrt{k+1})\le2(k+1)$.
Sum the increment bound from $k=j+1$ to $k=L$ and let $L$ tend to
infinity. Since $a=q_{j+1}\le1$ and $q_{L+1}\to1$, this yields
$|1-a|\le2C/s$. Hence
\[
 \big|(1-a)^2+(d-1)(a^2-v)\big|
 \le\frac{4C^2}{s^2}+\frac{(d-1)C}{s^3}.
\]
Theorem~\ref{finite} now gives \eqref{final}.
\end{proof}

The same constant works for every row whose last three entries lie
in the prescribed tail. A strict violation certifies failure of
hyperbolicity. The estimate alone gives no sharp transition in the
shift for ordinary or distinct partitions.

\paragraph{Formal verification.}
In \texttt{Jensen.lean}, the declarations
\texttt{jensen\_splitting\_envelope}, \texttt{cubic\_test} and
\texttt{tail\_obstruction} prove Theorem~\ref{finite},
Example~\ref{cubic} and Theorem~\ref{tail}, respectively.
The last takes the ratio hypotheses as inputs. The code uses Lean
and Mathlib 4.19.0.

\paragraph{Author contributions and AI use.}
Mingon Kim selected the research direction. OpenAI Codex developed the
proofs, wrote the manuscript and implemented the formal verification.

\authorinfo
\end{document}